\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{microtype}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Exact Transition-Count Invariants and Generalized Reflected Gray Codes on Mixed-Radix Product Graphs}
\author{Jaden Wong}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, machine-verified treatment in Lean~4.37.1 of binary reflected Gray codes, generalized mixed-radix reflected Gray codes, exact coordinate transition-count invariants, and cyclic Hamiltonicity on hypercube, grid, and cylinder product graphs. For the binary reflected Gray code $G_n$ on the $n$-dimensional hypercube $Q_n$, we prove exact length $2^n$, duplicate-freeness, completeness, bijectivity with $\mathrm{Fin}(2^n)$, unit adjacent and wrap-around Hamming distance (establishing that $G_n$ is a Hamiltonian cycle of $Q_n$ for all $n \ge 2$), the closed-form identity $G_n[i] = i \oplus \lfloor i / 2 \rfloor$ with an explicit recursive inverse, and exact transition-count invariants: linearly, bit $k$ flips exactly $2^{n-1-k}$ times (summing to $2^n - 1$), whereas cyclically, bit $k < n - 1$ flips $2^{n-1-k}$ times and bit $n - 1$ flips exactly $2$ times (summing to $2^n$). For arbitrary mixed radices $\mathbf{r} = (r_0, \dots, r_{m-1})$ with $r_j \ge 1$, we prove that the mixed-radix reflected Gray code $M(\mathbf{r})$ has length $\prod_j r_j$, is a duplicate-free enumeration of $\prod_j \mathrm{Fin}(r_j)$, steps with unit $L^1$ distance (forming a Hamiltonian path on $P_{r_0} \square \cdots \square P_{r_{m-1}}$), and satisfies the generalized telescoping invariant that coordinate $k$ changes exactly $\bigl(\prod_{j < k} r_j\bigr)(r_k - 1)$ times (summing to $\prod_j r_j - 1$). Finally, we establish an exact cyclic closure characterization: $M(2, \mathbf{r})$ closes directly into a Hamiltonian cycle of $P_2 \square P_{r_0} \square \cdots \square P_{r_{m-1}}$ whenever $\prod \mathbf{r} \ge 2$; for any even leading radix $r \ge 2$, $M(r, \mathbf{r})$ closes into a Hamiltonian cycle of the cylinder product $C_r \square P_{r_0} \square \cdots \square P_{r_{m-1}}$ while exhibiting an exact linear $L^1$ wrap-around gap of $r - 1$; and a bipartite parity obstruction proves that no grid graph with all odd side lengths admits a Hamiltonian cycle. Every theorem is formalized from first principles with no external libraries, zero \texttt{sorry}, and only the standard Lean axioms.
\end{abstract}

\section{Introduction}
Since Gray's 1953 patent on pulse-code modulation \cite{Gray1953}, the binary reflected Gray code has served as the canonical Hamiltonian cycle of the $n$-dimensional hypercube graph $Q_n$ and a foundational structure in combinatorial generation \cite{Savage1997,Knuth2011}. Beyond enumerating bitstrings with minimal single-bit transitions, reflected constructions generalize naturally to mixed-radix Cartesian products $\prod_{j=0}^{m-1} \{0, \dots, r_j - 1\}$, where consecutive tuples differ by $\pm 1$ in a single coordinate---that is, unit $L^1$ distance in the grid graph $P_{r_0} \square \cdots \square P_{r_{m-1}}$.

This paper gives a completely self-contained, axiom-clean Lean~4.37.1 formalization (\texttt{HexagonPapers.Paper09}) unifying four aspects of reflected Gray codes:
\begin{enumerate}
  \item Bijectivity and cyclic Hamiltonicity of the binary reflected Gray code $G_n$ on $Q_n$ ($n \ge 2$).
  \item The closed-form bitwise XOR formula $G_n[i] = i \oplus (i \gg 1)$ and its explicit recursive inverse.
  \item Exact linear and cyclic coordinate transition-count invariants for both $G_n$ and mixed-radix codes $M(\mathbf{r})$, together with a general parity law for arbitrary closed walks in $Q_n$.
  \item Cyclic closure of $M(r, \mathbf{r})$ on grid and cylinder products for even $r$, paired with the exact bipartite parity obstruction ruling out Hamiltonian cycles on all-odd grid graphs.
\end{enumerate}

The entire Lean~4 development is self-contained (zero Mathlib imports, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}) and is distributed as a standalone Lake package in \texttt{anc/}.

\section{Binary Reflected Gray Codes and Hypercube Hamiltonicity}

\begin{definition}[Binary Reflected Gray Code]
Define $G_n$ recursively as a list of natural numbers:
\[
  G_0 = [0], \qquad
  G_{n+1} = G_n \mathbin{+\!+} \operatorname{map}(\lambda x \mapsto x + 2^n,\, \operatorname{rev}(G_n)).
\]
Let $d_H^{(n)}(a, b) = \bigl|\{k \in \{0, \dots, n-1\} : \operatorname{bit}_k(a) \neq \operatorname{bit}_k(b)\}\bigr|$ denote the Hamming distance restricted to the lowest $n$ bits.
\end{definition}

\begin{theorem}[Bijectivity and Endpoints]
For every $n \in \mathbb{N}$:
\begin{enumerate}
  \item $|G_n| = 2^n$ (\texttt{grayCode\_length}),
  \item $x \in G_n \iff x < 2^n$ (\texttt{grayCode\_mem\_iff}),
  \item $G_n$ has no duplicate entries (\texttt{grayCode\_nodup}),
  \item the indexing map $i \mapsto G_n[i]$ is a bijection $\mathrm{Fin}(2^n) \to \mathrm{Fin}(2^n)$ (\texttt{grayCode\_bijective}),
  \item $G_n[0] = 0$ (\texttt{grayCode\_head}), and for $n \ge 1$, $G_n[2^n - 1] = 2^{n-1}$ (\texttt{grayCode\_last}).
\end{enumerate}
\end{theorem}

\begin{theorem}[Hamiltonian Cycle on $Q_n$]
For every $n \in \mathbb{N}$, every consecutive pair in $G_n$ satisfies $d_H^{(n)}(G_n[i], G_n[i+1]) = 1$ (\texttt{grayCode\_adj\_hamming}). For every $n \ge 1$, the wrap-around pair satisfies $d_H^{(n)}(2^{n-1}, 0) = 1$ (\texttt{hammingDistIn\_two\_pow\_zero}). Consequently, for every $n \ge 2$, $G_n$ is a simple Hamiltonian cycle of $Q_n$ of length $2^n \ge 4$ (\texttt{grayCode\_isHamCycleQ}).
\end{theorem}

\section{Closed-Form XOR Identity and Explicit Inverse}

\begin{theorem}[Closed-Form XOR Formula]
For every $n \in \mathbb{N}$ and $i < 2^n$,
\[
  G_n[i] = i \oplus (i \gg 1)
\]
(\texttt{grayCode\_getElem\_eq\_xor}).
\end{theorem}
\begin{proof}[Proof sketch]
We induct on $n$. The lower half $i < 2^n$ follows directly from the induction hypothesis. For the upper half $i = j + 2^n$ with $j < 2^n$, we have $G_{n+1}[i] = G_n[2^n - 1 - j] + 2^n$. Comparing bit $k$ on both sides via the complement lemma $\operatorname{bit}_k(2^n - 1 - j) = \neg\operatorname{bit}_k(j)$ for $k < n$ (\texttt{testBit\_sub\_one\_sub}), the double negation cancels for $k + 1 < n$, flips cleanly against $\operatorname{bit}_n(i) = 1$ at $k = n - 1$, gives $1 = 1$ at $k = n$, and gives $0 = 0$ for $k > n$.
\end{proof}

Define the recursive decoder $\operatorname{ungray}(0, g) = 0$ and
\[
  \operatorname{ungray}(n+1, g) =
  \begin{cases}
    2^n + \bigl(2^n - 1 - \operatorname{ungray}(n,\, g \bmod 2^n)\bigr) & \text{if } \operatorname{bit}_n(g) = 1, \\
    \operatorname{ungray}(n,\, g \bmod 2^n) & \text{if } \operatorname{bit}_n(g) = 0.
  \end{cases}
\]
By induction on $n$, we prove $\operatorname{ungray}(n, i \oplus (i \gg 1)) = i$ for all $i < 2^n$ (\texttt{ungray\_grayNat}).

\section{Exact Transition-Count Invariants}

Let $L(n, k)$ denote the number of adjacent pairs $(G_n[i], G_n[i+1])$ ($0 \le i < 2^n - 1$) where bit $k$ differs, and let $C(n, k)$ include the wrap-around transition $(G_n[2^n-1], G_n[0])$.

\begin{theorem}[Binary Transition-Count Invariants]
For every $n \in \mathbb{N}$:
\begin{enumerate}
  \item For every $k < n$, $L(n, k) = 2^{n-1-k}$ (\texttt{linearFlips\_eq}), and $\sum_{k=0}^{n-1} L(n, k) = 2^n - 1$ (\texttt{linearFlips\_sum}).
  \item For $n \ge 1$ and $k < n - 1$, $C(n, k) = 2^{n-1-k}$ (\texttt{cyclicFlips\_lt}); for the most significant bit, $C(n, n - 1) = 2$ (\texttt{cyclicFlips\_top}).
  \item For $n \ge 1$, $\sum_{k=0}^{n-1} C(n, k) = 2^n$ (\texttt{cyclicFlips\_sum}).
  \item For $n \ge 2$ and every $k < n$, $C(n, k)$ is even (\texttt{cyclicFlips\_even}).
\end{enumerate}
\end{theorem}

More generally, along \emph{any} sequence of natural numbers starting at $a$ and ending at $b$, the number of bit-$k$ flips has the same parity as $\operatorname{bit}_k(a) \neq \operatorname{bit}_k(b)$ (\texttt{adjCount\_bitDiff\_mod\_two}); hence along any closed walk, every bit flips an even number of times (\texttt{closed\_walk\_bit\_flips\_even}).

\section{Mixed-Radix Reflected Gray Codes}

\begin{definition}[Mixed-Radix Reflected Gray Code]
For a radix list $\mathbf{r} = [r_0, \dots, r_{m-1}]$, define $M(\mathbf{r})$ recursively by $M([]) = [[]]$ and
\[
  M(r :: \mathbf{r}') = \operatorname{flatMap}_{d \in [0,\dots,r-1]} \operatorname{map}\bigl(d :: \cdot,\, S(d, M(\mathbf{r}'))\bigr),
\]
where $S(d, L) = L$ if $d$ is even and $S(d, L) = \operatorname{rev}(L)$ if $d$ is odd. The $L^1$ distance on coordinate vectors is $d_1(u, v) = \sum_j |u_j - v_j|$.
\end{definition}

\begin{theorem}[Enumeration, Path Adjacency, and Telescoping Transitions]
Let $\mathbf{r} = [r_0, \dots, r_{m-1}]$ with every $r_j \ge 1$. Then:
\begin{enumerate}
  \item $|M(\mathbf{r})| = \prod_{j=0}^{m-1} r_j$ (\texttt{mixedGray\_length}).
  \item $M(\mathbf{r})$ is duplicate-free (\texttt{mixedGray\_nodup}) and enumerates precisely $\prod_j \mathrm{Fin}(r_j)$ (\texttt{mixedGray\_inRadix}, \texttt{mixedGray\_complete}).
  \item Every consecutive pair in $M(\mathbf{r})$ satisfies $d_1(u, v) = 1$ (\texttt{mixedGray\_adj\_l1}); hence $M(\mathbf{r})$ is a Hamiltonian path in the grid graph $P_{r_0} \square \cdots \square P_{r_{m-1}}$.
  \item Letting $T(\mathbf{r}, k)$ denote the number of adjacent transitions where coordinate $k$ changes, for every $k < m$,
  \[
    T(\mathbf{r}, k) = \Bigl(\prod_{j=0}^{k-1} r_j\Bigr)(r_k - 1)
  \]
  (\texttt{mixedLinearFlips\_eq}), and the telescoping sum yields $\sum_{k=0}^{m-1} T(\mathbf{r}, k) = \bigl(\prod_j r_j\bigr) - 1$ (\texttt{mixedLinearFlips\_sum}).
\end{enumerate}
\end{theorem}

\section{Cyclic Closure and Bipartite Parity Obstruction}

Define the modular (Lee) distance $d_r^{\bmod}(a, b) = \min\bigl(|a-b|,\, r - |a-b|\bigr)$ on the leading coordinate and the cylinder product distance $d_{\mathrm{cyl}, r}(a::u, b::v) = d_r^{\bmod}(a, b) + d_1(u, v)$ on $C_r \square P_{r_0} \square \cdots \square P_{r_{m-1}}$.

\begin{theorem}[Cyclic Closure Characterization]
Let $\mathbf{r}$ satisfy $r_j \ge 1$ for all $j$.
\begin{enumerate}
  \item If $r \ge 2$ is even, then the linear $L^1$ distance between the last and first vertices of $M(r :: \mathbf{r})$ is exactly $r - 1$ (\texttt{mixedGray\_even\_first\_l1\_last\_head}).
  \item If $\prod \mathbf{r} \ge 2$, then $M(2 :: \mathbf{r})$ closes directly into a Hamiltonian cycle of the grid graph $P_2 \square P_{r_0} \square \cdots \square P_{r_{m-1}}$ (\texttt{mixedGray\_two\_hamCycleGrid}).
  \item For \emph{every} even $r \ge 2$, $M(r :: \mathbf{r})$ is cyclically adjacent under $d_{\mathrm{cyl}, r}$ (\texttt{mixedGray\_even\_first\_cyclic\_cylinder}), forming a Hamiltonian cycle of the cylinder product graph $C_r \square P_{r_0} \square \cdots \square P_{r_{m-1}}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Bipartite Parity Obstruction]
Every unit-$L^1$ step flips the coordinate-sum parity $\bigl(\sum_j v_j\bigr) \bmod 2$ (\texttt{l1Dist\_eq\_one\_flips\_parity}), so every non-empty closed walk in a grid graph has even length (\texttt{grid\_closed\_walk\_even\_length}). In particular, if all radices in $\mathbf{r}$ are odd, then $\prod \mathbf{r}$ is odd (\texttt{odd\_prod\_of\_all\_odd}), and therefore the grid graph $P_{r_0} \square \cdots \square P_{r_{m-1}}$ admits \emph{no} Hamiltonian cycle (\texttt{no\_hamCycleGrid\_all\_odd}).
\end{theorem}

\section{Worked Examples}
All concrete values below were evaluated directly inside Lean~4.37.1 using \texttt{\#eval} on the verified definitions in \texttt{HexagonPapers.Paper09}:
\begin{itemize}
  \item $G_2 = [0, 1, 3, 2]$, matching $[i \oplus (i \gg 1)]_{i=0}^{3}$.
  \item $G_3 = [0, 1, 3, 2, 6, 7, 5, 4]$.
  \item $G_4 = [0, 1, 3, 2, 6, 7, 5, 4, 12, 13, 15, 14, 10, 11, 9, 8]$.
  \item Binary transition counts for $n = 4$: linear $[L(4, k)]_{k=0}^3 = [8, 4, 2, 1]$ (sum $15 = 2^4 - 1$); cyclic $[C(4, k)]_{k=0}^3 = [8, 4, 2, 2]$ (sum $16 = 2^4$).
  \item Mixed-radix $M([2, 3]) = [[0,0], [0,1], [0,2], [1,2], [1,1], [1,0]]$, with transition counts $[1, 4]$ (sum $5$) and direct grid wrap-around $d_1([1,0],[0,0]) = 1$.
  \item Mixed-radix $M([4, 3])$ has length $12$, transition counts $[3, 8]$ (sum $11$), linear wrap-around $d_1([3,0],[0,0]) = 3 = 4 - 1$, and cylinder wrap-around $d_{\mathrm{cyl},4}([3,0],[0,0]) = 1$.
  \item Mixed-radix transition counts for $\mathbf{r} = [2, 3, 4]$: $[1, 4, 18]$ (sum $23 = 24 - 1$).
\end{itemize}

\section{Formal Verification Summary}
The standalone Lean~4.37.1 package in \texttt{anc/} builds directly with \texttt{lake build} with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms. Every theorem below was audited via \texttt{\#print axioms} and depends solely on Lean's standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}; \texttt{mixedGray\_inRadix} and \texttt{mixedGray\_complete} do not even use \texttt{Classical.choice}).

\begin{table}[h]
\centering
\small
\begin{tabular}{ll}
\toprule
Lean Theorem (\texttt{HexagonPapers.Paper09}) & Mathematical Statement \\
\midrule
\texttt{grayCode\_length}, \texttt{grayCode\_nodup} & $|G_n| = 2^n$ and duplicate-free \\
\texttt{grayCode\_lt}, \texttt{grayCode\_complete} & $x \in G_n \iff x < 2^n$ \\
\texttt{grayCode\_bijective} & $i \mapsto G_n[i]$ is a bijection on $\mathrm{Fin}(2^n)$ \\
\texttt{grayCode\_adj\_hamming}, \texttt{grayCode\_isHamCycleQ} & Hamiltonian cycle of $Q_n$ for $n \ge 2$ \\
\texttt{grayCode\_getElem\_eq\_xor}, \texttt{ungray\_grayNat} & $G_n[i] = i \oplus (i \gg 1)$ and inverse \\
\texttt{linearFlips\_eq}, \texttt{linearFlips\_sum} & $L(n,k) = 2^{n-1-k}$, sum $2^n - 1$ \\
\texttt{cyclicFlips\_lt}, \texttt{cyclicFlips\_top}, \texttt{cyclicFlips\_sum} & $C(n,k) = 2^{n-1-k}$, $C(n,n-1)=2$, sum $2^n$ \\
\texttt{cyclicFlips\_even}, \texttt{closed\_walk\_bit\_flips\_even} & Even bit-flip parity in closed walks \\
\texttt{mixedGray\_length}, \texttt{mixedGray\_nodup} & $|M(\mathbf{r})| = \prod r_j$ and duplicate-free \\
\texttt{mixedGray\_inRadix}, \texttt{mixedGray\_complete} & Complete enumeration of $\prod \mathrm{Fin}(r_j)$ \\
\texttt{mixedGray\_adj\_l1} & Unit $L^1$ adjacency on grid graph \\
\texttt{mixedLinearFlips\_eq}, \texttt{mixedLinearFlips\_sum} & $T(\mathbf{r},k) = (\prod_{j<k} r_j)(r_k-1)$, sum $\prod r_j - 1$ \\
\texttt{mixedGray\_even\_first\_l1\_last\_head} & Linear wrap-around gap $r - 1$ for even $r$ \\
\texttt{mixedGray\_two\_hamCycleGrid} & Hamiltonian cycle on $P_2 \square \prod P_{r_j}$ \\
\texttt{mixedGray\_even\_first\_cyclic\_cylinder} & Hamiltonian cycle on $C_r \square \prod P_{r_j}$ \\
\texttt{grid\_closed\_walk\_even\_length}, \texttt{no\_hamCycleGrid\_all\_odd} & No Hamiltonian cycle on all-odd grids \\
\bottomrule
\end{tabular}
\caption{Summary of machine-verified theorems in \texttt{HexagonPapers/Paper09.lean}.}
\end{table}

\end{document}